\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={A two-term endpoint crossover for finite Hardy matrices},
  pdfauthor={Yiheng Fang}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\,\mathrm{d}}

\title{A two-term endpoint crossover for finite Hardy matrices}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(d_N(p)\) be the \(p\)th power of the induced \(\ell^p\) norm of the
\(N\times N\) matrix of arithmetic means. We determine its deficit from
the infinite Hardy constant \(Q^p\), where \(Q=p/(p-1)\), as \(p\) decreases
to one and \(N\) grows. If \(\tau=(\log N)/(Q-1)-\log Q\) stays in a
compact subset of the real line, the deficit converges uniformly to
\(\Phi^{-1}(\tau)\) for an explicit decreasing function \(\Phi\).
We compute the first correction in the relation between \(\tau\) and
\((Q-1)(Q^p/d_N(p)-1)\). A uniform summable estimate for the
scalar shooting recurrence separates the contribution of the initial
discrete steps from that of the continuous passage time. We also give
a finite error bound for estimating the logarithm of the stopping index
by a short recurrence followed by one quadrature.
\end{abstract}

\noindent\textbf{Keywords.}
Hardy matrix, induced matrix norm, finite sections, endpoint asymptotics,
shooting method.

\section{Introduction and main result}

The finite Hardy matrix \(H_N\) has entries \(1/k\) in the first \(k\)
positions of row \(k\) and zeros elsewhere. For \(1<p<\infty\), put
\begin{equation}\label{eq:norm}
 d_N(p)=\|H_N\|_{p\to p}^{\,p}
 =\max_{a\ne0}
 \frac{\displaystyle\sum_{k=1}^N
        \left|\frac{1}{k}\sum_{j=1}^k a_j\right|^p}
      {\displaystyle\sum_{j=1}^N |a_j|^p}.
\end{equation}
At \(p=1\) the largest column sum gives the harmonic sum
\(\sum_{k=1}^N 1/k\). For each fixed \(p>1\), the sharp infinite
Hardy inequality gives \(d_N(p)\uparrow Q^p\) as \(N\to\infty\),
where \(Q=p/(p-1)\). Indeed, padding a vector with zeros proves
monotonicity, and testing finitely supported vectors recovers the
infinite norm in the limit. We study the matrix orders for which
\(Q^p-d_N(p)\) stays of order one as \(p\downarrow1\).

Ackermans~\cite[\S\S 2--7]{Ackermans1964} studied the large-\(N\)
asymptotics at fixed power. Gao~\cite[Theorem 1.1 and \S 3]{Gao2007}
used a breakdown index for weighted finite sections with fixed
\(p\ge2\). Dimitrov, Gadjev and Ismail~\cite{DGI2024} treated the
Hilbert space case, where \(d_N(2)\) is the largest eigenvalue of
\(H_N^{\mathsf T}H_N\). For every \(p>1\),
Gadjev~\cite[Theorem 1.2]{Gadjev2026} bounded the deficit above and
below for \(N\ge2\) by positive multiples of \((\log N)^{-2}\).
The constants in these bounds depend on \(p\).

Huang~\cite[Theorems 1.1 and 1.2]{Huang2026} developed a scalar
shooting method for power means and obtained expansions to all orders
uniformly on compact subsets of the parameter range \((-1,\infty)\).
For \eqref{eq:norm} his parameter is \(Q-1\). It diverges in the
limit considered here, a double scaling problem identified
in~\cite[\S 8]{Huang2026}. We use his shooting recurrence and
telescoping phase comparison. The main estimate below bounds the
error in each step by a summable sequence independent of \(Q\).
It allows the initial steps to contribute a definite constant to
the first correction even as the number of steps tends to infinity.

All logarithms are natural. Write
\begin{equation}\label{eq:scale}
 m=Q-1=\frac{1}{p-1},\qquad
 \tau=\frac{\log N}{m}-\log Q,\qquad
 D=m\left(\frac{Q^p}{d_N(p)}-1\right).
\end{equation}
Thus \(N=(Qe^\tau)^m\). For \(s>0\) define
\begin{align}
 G_s(u)&=e^u-1-u+s, \nonumber\\
 \Phi(s)&=\lim_{R\to\infty}
   \left(\int_{-R}^{\infty}\frac{\dd u}{G_s(u)}-\log R\right),
 \label{eq:phi}\\
 J(s)&=\frac12\int_{\R}\frac{u^2 e^u}{G_s(u)^2}\dd u .
 \label{eq:J}
\end{align}
The discrete contribution is determined by
\begin{equation}\label{eq:b}
 b_1=1,\qquad (k+1)b_{k+1}=k e^{1/k}b_k+1,\qquad
 B=\lim_{k\to\infty}(b_k-\log k).
\end{equation}

\begin{theorem}[Endpoint crossover]\label{thm:main}
The quantities in \eqref{eq:phi}--\eqref{eq:b} exist and are finite.
The map \(\Phi\colon(0,\infty)\to\R\) is a continuous strictly
decreasing bijection, and \(J\) is continuous.
For every compact \(K\subset\R\) there are \(0<a<b<\infty\)
such that, for all sufficiently large \(Q\) and all positive integers
\(N\) with \(\tau\in K\), one has \(a<D<b\). Uniformly over these
integers as \(Q\to\infty\),
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \tau=\Phi(D)+\frac{D-1+J(D)-B}{Q}+o(Q^{-1}).}
\end{equation}
In particular, with the same uniformity,
\begin{equation}\label{eq:deficit}
 D=\Phi^{-1}(\tau)+o(1),\qquad
 Q^p-d_N(p)=\Phi^{-1}(\tau)+o(1).
\end{equation}
The limiting profile satisfies
\begin{equation}\label{eq:ends}
 \Phi^{-1}(t)\sim\frac{2\pi^2}{t^2}\quad(t\to+\infty),\qquad
 \Phi^{-1}(t)\sim e^{-t}\quad(t\to-\infty).
\end{equation}
\end{theorem}

The two limits in \eqref{eq:ends} describe the profile after taking
the endpoint limit. The uniformity in \eqref{eq:main} is on compact
\(\tau\)-sets. For example, for fixed \(L>0\), choosing \(N\) to be
the nearest integer to \((Qe^{\Phi(L)})^m\) makes the deficit tend to
\(L\). Section~\ref{sec:invert} gives an explicit first-order formula
for this deficit at general \(\tau\).

The origin of the scale in \eqref{eq:scale} can be seen by prescribing
a trial value \(s>0\) for \(D\). The recurrence in
Section~\ref{sec:shoot} then determines a stopping index \(n\).
In units of \((\log n)/m\), the passage integral has a logarithmic
divergence at its lower limit, which contributes \(\log Q\).
After subtraction, the integral yields \(\Phi(s)\) and the correction
\((s-2+J(s))/Q\). The discrete steps contribute a further
\((1-B)/Q\), as shown in Section~\ref{sec:phase}. A comparison of
stopping indices then localizes the unknown \(D\).
Section~\ref{sec:numerics} gives a finite truncation bound and
numerical examples.

\section{The limiting profile}\label{sec:profile}

Convexity gives \(G_s(u)\ge s\), and \(G_s(-v)\ge v/2\) for \(v\ge2\).
Subtracting the divergent part at the negative end gives
\begin{equation}\label{eq:regular}
 \Phi(s)=\int_{-1}^{\infty}\frac{\dd u}{G_s(u)}
 +\int_1^\infty
 \left(\frac{1}{v+s-1+e^{-v}}-\frac1v\right)\dd v .
\end{equation}
The second integrand is \(O(v^{-2})\) at infinity, locally uniformly
in \(s>0\). The first integrand is \(O(e^{-u})\) at positive infinity.
These bounds prove existence and continuity. The integrand in
\eqref{eq:J} is \(O(e^u)\) as \(u\to-\infty\) and \(O(u^2e^{-u})\)
as \(u\to\infty\), so \(J\) is finite and continuous as well.
Differentiation in \eqref{eq:regular} gives
\begin{equation}\label{eq:derivative}
 \Phi'(s)=-\int_{\R}\frac{\dd u}{G_s(u)^2}<0 .
\end{equation}
Indeed, the differentiated integrands have locally uniform integrable
bounds of order \(|u|^{-2}\) and \(e^{-2u}\) on the respective tails.
In particular \(\Phi'\) is continuous.

For \(0<s\le1\) the contribution outside \([-1,1]\) to
\eqref{eq:regular} is bounded uniformly, since \(e^u-1-u\) is
strictly positive away from zero and the tail bounds persist.
On \([-1,1]\), Taylor's formula gives \(e^u-1-u\ge u^2/(2e)\).
Substituting \(u=\sqrt{s}\,x\) on this interval yields
\[
 \lim_{s\downarrow0}\sqrt{s}\,\Phi(s)
 =\int_{\R}\frac{\dd x}{1+x^2/2}=\pi\sqrt{2}.
\]
Here the scaled integrand, extended by zero, is dominated by
\((1+x^2/(2e))^{-1}\).

For \(s>1\), replacing \(v+s-1+e^{-v}\) by \(v+s-1\) on the entire
negative half of \eqref{eq:phi}, with \(v=-u\), changes the integral
by at most \(\int_0^\infty e^{-v}(s-1)^{-2}\dd v=(s-1)^{-2}\).
The resulting renormalized integral equals \(-\log(s-1)\).
The positive half tends to zero by domination by \(1/G_1\).
Thus \(\Phi(s)=-\log s+o(1)\) as \(s\to\infty\).
Together with \eqref{eq:derivative} these limits prove bijectivity
and, by inversion, \eqref{eq:ends}.

\section{The extremal vector and the stopping index}\label{sec:shoot}

The maximum in \eqref{eq:norm} is attained by compactness of the
unit sphere. Positivity of the matrix entries on and below the diagonal
allows us to take a nonnegative real maximizer \(a\) by replacing
each coordinate by its absolute value. Set
\[
 A_k=(H_N a)_k,\qquad \lambda=\frac{1}{d_N(p)} .
\]
The maximizing vector is a global maximizer over all real vectors,
and \(|x|^p\) is differentiable at zero. Differentiating the quotient
therefore gives
\begin{equation}\label{eq:stationary}
 a_j^{p-1}=\lambda\sum_{k=j}^N\frac{A_k^{p-1}}{k},
 \qquad 1\le j\le N .
\end{equation}
Since \(A_N>0\), every entry of \(a\) is positive. Put \(a_{N+1}=0\)
and \(z_k=(a_k/A_k)^{p-1}\) for \(1\le k\le N\). Subtracting
successive equations in \eqref{eq:stationary}, with an empty sum at
\(N+1\), yields
\[
 w_k=z_k-\frac{\lambda}{k}
     =\left(\frac{a_{k+1}}{A_k}\right)^{p-1}.
\]
As \(a_{k+1}=A_k w_k^m\), we have
\(A_{k+1}/A_k=(k+w_k^m)/(k+1)\) for \(k<N\). Consequently
\begin{equation}\label{eq:shoot}
 z_1=1,\qquad z_{k+1}=T_h(w_k),\qquad
 T_h(w)=w\left(\frac{1+h}{1+h w^m}\right)^{1/m},
 \qquad h=\frac1k .
\end{equation}
The terminal condition is \(w_N=0\), with \(w_k>0\) for \(k<N\).
We set \(z_{N+1}=0\).

For comparison with Huang~\cite[Theorem 1.1 and (7)]{Huang2026},
take \(x_j=a_j^p\) and \(t=1/p\). The power mean of order \(t\)
of the first \(k\) entries of \(x\) then equals \(A_k^p\).
His parameters and state are \(q=t/(1-t)=m\),
\(\Lambda=1/\lambda\) and \(y_k^{\mathrm H}=\Lambda z_k\).
Since \(y_k^{\mathrm H}-h=\Lambda w_k\), multiplying
\eqref{eq:shoot} by \(\Lambda\) gives precisely
\[
 y_{k+1}^{\mathrm H}=(y_k^{\mathrm H}-h)
 \left(\frac{1+h}
 {1+h((y_k^{\mathrm H}-h)/\Lambda)^q}\right)^{1/q},
 \qquad Ny_N^{\mathrm H}=1,
\]
where the last equality is the terminal condition.

Now let \(\lambda>0\) be arbitrary. Start at \(z_1=1\) and apply
\eqref{eq:shoot} while \(w_k=z_k-\lambda/k>0\).
At the first \(k\) with \(w_k\le0\), set \(z_{k+1}=0\) and stop.
Write \(n(\lambda)\) for this index, with \(n(\lambda)=\infty\)
if the iteration continues indefinitely.

\begin{lemma}\label{lem:order}
For fixed \(p>1\), the map \(\lambda\mapsto n(\lambda)\) is
nonincreasing, and \(n(1/d_N(p))=N\).
\end{lemma}
\begin{proof}
On \([0,1]\), \(T_h\) increases from zero to one and \(T_h(w)\ge w\).
The monotonicity follows by taking the \(m\)th power in
\eqref{eq:shoot}. Thus all states before termination belong to
\((0,1]\). If \(\lambda_2>\lambda_1\) and
\(z_k^{(2)}\le z_k^{(1)}\), then \(w_k^{(2)}<w_k^{(1)}\).
If both iterations continue, \(T_h\) preserves the ordering.
If the first stops, the second must already have stopped or must stop
at that step. Induction from the common initial value proves the
comparison. The identity follows from \eqref{eq:stationary} and the
terminal condition.
\end{proof}

\section{Uniform comparison with the passage integral}\label{sec:phase}

Fix \(I=[a,b]\subset(0,\infty)\). Throughout this section and
Section~\ref{sec:integral}, all estimates and limits are uniform for
\(s\in I\). Positive constants \(c,C\) may depend on \(I\) and may
change between occurrences. Take \(Q\ge3\) and put
\begin{equation}\label{eq:parameter}
 z_*=Q^{-1/m},\qquad
 \lambda=\lambda_Q(s)=Q^{-p}(1+s/m)=\frac{z_*}{Q}(1+s/m),
 \qquad f(z)=\lambda-\frac{z-z^Q}{m}.
\end{equation}
Write \(n=n(\lambda_Q(s))\). The maximum of \((z-z^Q)/m\)
on \([0,1]\) occurs at \(z_*\) and equals \(Q^{-p}\). In particular,
\begin{equation}\label{eq:drift}
 |f'(z)|=\frac{|Qz^{Q-1}-1|}{m}\le1,\qquad
 \min_{[0,1]} f=f(z_*)=\frac{z_*s}{mQ}>0 .
\end{equation}

In the time variable \(\log k\), the differential equation
\(\dot z=-f(z)\) suggests comparing
\begin{equation}\label{eq:phase}
 P_k=\int_{z_{k+1}}^{z_k}\frac{\dd t}{f(t)}
 \qquad\text{and}\qquad
 \ell_k=\log(1+1/k).
\end{equation}
The oriented integrals in \eqref{eq:phase} include the final step,
so the sum of the \(P_k\) telescopes regardless of the signs of the
increments.
This is the phase comparison of Huang~\cite[(51)--(54)]{Huang2026},
with \(P_k-\ell_k\) having the opposite sign to the defect in his
equation (53). The minimum in \eqref{eq:drift} is of order \(Q^{-2}\).
Using only this minimum for the first few steps would lose uniform
control of the reciprocal of \(f\).

\begin{lemma}[Uniform step estimate]\label{lem:step}
For all sufficiently large \(Q\), the iteration stops in finite time
and \(n>\lfloor Q^3\rfloor\). Its errors satisfy
\begin{equation}\label{eq:majorant}
 |P_k-\ell_k|\le Ck^{-4/3}\quad (k<n),\qquad
 |P_n-\ell_n|\le C/n .
\end{equation}
\end{lemma}
\begin{proof}
Consider a nonterminal step and write \(z=z_k\), \(h=1/k\),
\(w=z-\lambda h\), \(z'=z_{k+1}\). The exponent
\[
 L=\frac{\log(1+h)-\log(1+h w^m)}{m}
   =\frac{h(1-w^m)}{m}+O(h^2/m)
\]
lies in \([0,h/m]\). Expanding \(z'=we^L\) gives
\(z'=w+h(w-w^Q)/m+O(h^2/m)\). The function \((w-w^Q)/m\)
is \(1\)-Lipschitz by \eqref{eq:drift}, and
\(|z-w|=\lambda h\le Ch/m\). Hence
\begin{equation}\label{eq:increment}
 |z-z'-h f(z)|\le Ch^2/m,\qquad |z-z'|\le Ch/m .
\end{equation}

We claim that throughout the segment joining \(z\) and \(z'\),
\begin{equation}\label{eq:segment}
 m f(t)\ge c k^{-1/3}.
\end{equation}
For \(k>Q^3\), \eqref{eq:drift} suffices since
\(z_*\to1\), \(s\ge a\) and \(k^{-1/3}<Q^{-1}\).
For earlier steps set \(M=\lfloor Q^3\rfloor\) and
\(S_j=\sum_{i=1}^j 1/i\), with \(S_0=0\). Since \(T_h(w)\ge w\),
induction gives \(z_k\ge1-\lambda S_{k-1}\) and
\(w_k\ge1-\lambda S_k\) as long as step \(k\) is reached.
For \(k\le M\) the latter lower bound is \(1-O(\log Q/Q)>0\).
Thus \(n>M\) and all \(z_j\), \(1\le j\le M+1\), lie in
\([1-C\log Q/Q,1]\).

To estimate \(z_j^Q\) on this range, set \(y_j=z_j^{-m}\).
Taking inverse powers in \eqref{eq:shoot} gives the exact update
\begin{equation}\label{eq:y}
 y_{k+1}=\alpha_k y_k+\frac{h}{1+h},\qquad
 \alpha_k=\frac{(1-\lambda h/z_k)^{-m}}{1+h}.
\end{equation}
Since \(m\lambda=z_*(m+s)/Q=1+O(\log Q/Q)\) and
\(0\le\lambda h/z_k\le Ch/Q\), Taylor's formula yields
\begin{align*}
 \log\alpha_k
 &=h\,m\lambda/z_k-\log(1+h)+O(h^2/Q)\\
 &\le C\bigl(h\log Q/Q+h^2\bigr).
\end{align*}
The upper bounds sum to \(O(1)\) for \(1\le k\le M\), since
\(S_M\le1+\log M\). Every product of consecutive \(\alpha_k\)
in this range is therefore bounded above by a common constant.
Iterating \eqref{eq:y} from \(y_1=1\) gives
\begin{equation}\label{eq:ygrowth}
 y_j\le C(1+\log j),\qquad 1\le j\le M+1 .
\end{equation}
Both endpoints \(x\) of the step are at least \(1/2\) and satisfy
\(x^Q=x\,x^m\ge c/(1+\log(k+1))\).
This bound persists between them, so
\[
 m f(t)=m\lambda-t+t^Q
 \ge\frac{c}{1+\log(k+1)}-C\frac{\log Q}{Q}
 \ge\frac{c'}{1+\log(k+1)} .
\]
The last step uses \((1+\log(M+1))\log Q/Q\to0\).
Since \(1+\log(k+1)\le C k^{1/3}\), this proves \eqref{eq:segment}.

Let \(F\) be the minimum of \(f\) on the step segment. Integrating
\(|1/f(t)-1/f(z)|\le |t-z|/F^2\) in either orientation and using
\eqref{eq:increment} gives
\begin{equation}\label{eq:reciprocal}
 \left|P_k-\frac{z-z'}{f(z)}\right|
 \le\frac{|z-z'|^2}{2F^2},\qquad
 \left|\frac{z-z'}{f(z)}-h\right|\le\frac{Ch^2}{mF}.
\end{equation}
Since \(0\le h-\ell_k\le h^2/2\), we obtain
\[
 |P_k-\ell_k|
 \le Ch^2\bigl((mF)^{-2}+(mF)^{-1}+1\bigr)
 \le Ck^{-4/3}
\]
by \eqref{eq:segment}.

If the run were infinite, summation through step \(j\) would give
\(\int_{z_{j+1}}^1\dd t/f(t)=\log(j+1)+O(1)\), contradicting
finiteness of \(\int_0^1\dd t/f(t)\) for fixed \(Q,s\).
At the stop, \(0<z_n\le\lambda/n\), and
\(f(t)\ge\lambda-t/m\ge\lambda(1-1/m)\) on \([0,z_n]\).
Thus \(0\le P_n\le2/n\), which proves the terminal estimate.
\end{proof}

\begin{lemma}[Accumulated discrete correction]\label{lem:discrete}
The limit \(B\) in \eqref{eq:b} exists, and uniformly on \(I\),
\begin{equation}\label{eq:discrete}
 \int_0^1\frac{\dd t}{f(t)}=\log n+B-1+o(1).
\end{equation}
\end{lemma}
\begin{proof}
For each fixed \(k\), \eqref{eq:y} and the expansion of
\(\log\alpha_k\) give \(\alpha_k\to e^{1/k}/(1+1/k)\) uniformly.
Induction now yields \(y_k\to b_k\).
With \(y=t^{-m}\), one has \(\dd t=-t^Q\dd y/m\), and
\[
 P_k=\int_{y_k}^{y_{k+1}}
      \frac{t^Q}{m\lambda-t+t^Q}\dd y,\qquad t=y^{-1/m}.
\]
By \eqref{eq:ygrowth}, the endpoints stay in a bounded subinterval
of \([1,\infty)\) for this fixed step. On that interval \(t\to1\),
\(t^Q=t/y\to1/y\) and \(m\lambda\to1\) uniformly. The integrand
therefore tends uniformly to one, so \(P_k\to b_{k+1}-b_k\).

It follows from \eqref{eq:majorant} that
\(\sum_{k\ge1}(b_{k+1}-b_k-\ell_k)\) converges absolutely.
Its partial sum through step \(j\) equals
\(b_{j+1}-1-\log(j+1)\), proving existence of \(B\) and identifying
the sum as \(B-1\).
Extend the sequence \(P_k-\ell_k\) for \(k<n\) by zero for \(k\ge n\).
Each finite initial sum converges uniformly, and the remaining tail
is bounded by the corresponding tail of \(\sum_k Ck^{-4/3}\).
Consequently the sum of the extended sequence tends uniformly to
\(B-1\). Adding the terminal error costs \(O(1/n)=o(1)\).
The passage integrals telescope, and
\(\sum_{k=1}^n\ell_k=\log(n+1)=\log n+o(1)\), proving
\eqref{eq:discrete}.
\end{proof}

\section{Expansion of the passage integral}\label{sec:integral}

To resolve the minimum of \(f\), introduce
\[
 u=Q(z/z_*-1),\qquad U_Q=Q(z_*^{-1}-1),\qquad
 G_{Q,s}(u)=(1+u/Q)^Q-1-u+s
\]
for \(u\ge -Q\). Since \(z_*^m=1/Q\), we have
\[
 z^Q=\frac{z_*}{Q}(1+u/Q)^Q,\qquad
 m f(z)=\frac{z_*}{Q}G_{Q,s}(u).
\]
Consequently
\begin{equation}\label{eq:rescale}
 \frac1m\int_0^1\frac{\dd z}{f(z)}
 =\int_{-Q}^{U_Q}\frac{\dd u}{G_{Q,s}(u)} .
\end{equation}
The two ends of the interval recede at different rates. Each affects
the coefficient of \(Q^{-1}\).

\begin{lemma}\label{lem:integral}
Uniformly for \(s\in I\),
\begin{equation}\label{eq:integral}
 \int_{-Q}^{U_Q}\frac{\dd u}{G_{Q,s}(u)}
 =\log Q+\Phi(s)+\frac{s-2+J(s)}{Q}+o(Q^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
First use \(G_s\) in place of \(G_{Q,s}\).
At the negative end, \eqref{eq:regular} gives
\begin{align}
 \int_{-Q}^{\infty}\frac{\dd u}{G_s(u)}-\log Q-\Phi(s)
 &=\int_Q^\infty
   \left(\frac1v-\frac{1}{v+s-1+e^{-v}}\right)\dd v \nonumber\\
 &=\log\left(1+\frac{s-1}{Q}\right)+O(e^{-Q}/Q^2).
 \label{eq:left}
\end{align}
Indeed, deleting \(e^{-v}\) costs at most
\(4\int_Q^\infty e^{-v}v^{-2}\dd v\).
At the positive end,
\[
 U_Q=Q\bigl(\exp((\log Q)/m)-1\bigr)
     =\log Q+O((\log Q)^2/Q).
\]
For large \(u\), \(1/G_s(u)=e^{-u}+O((1+u)e^{-2u})\), hence
\begin{equation}\label{eq:right}
 \int_{U_Q}^\infty\frac{\dd u}{G_s(u)}
 =e^{-U_Q}+O((1+U_Q)e^{-2U_Q})=Q^{-1}+o(Q^{-1}).
\end{equation}
Subtracting \eqref{eq:right} from the integral in \eqref{eq:left}
leaves the coefficient \((s-1)-1=s-2\).

It remains to integrate the difference of the reciprocal denominators.
For \(-Q\le u\le U_Q\) set
\[
 E_Q(u)=Q\bigl(e^u-(1+u/Q)^Q\bigr).
\]
The inequality \(1+x\le e^x\) gives \(E_Q\ge0\). Taylor expansion of
\(Q\log(1+u/Q)\) on bounded intervals gives local uniform convergence
to \(u^2e^u/2\) for \(E_Q\). For \(-Q/2\le u\le U_Q\), we have
\(|u/Q|\le1/2\) for large \(Q\), so
\[
 0\le u-Q\log(1+u/Q)\le Cu^2/Q,\qquad
 0\le E_Q(u)\le Cu^2e^u .
\]
The second bound follows from \(1-e^{-x}\le x\) for \(x\ge0\).
On the remaining interval \([-Q,-Q/2)\),
\(E_Q(u)\le Qe^u\le2u^2e^u\).

Both \(G_{Q,s}\) and \(G_s\) are at least \(a\) by convexity and the
tangent at zero. For \(u\le-2\) both are at least \(|u|/2\).
On \(0\le u\le U_Q\),
\[
 (1+u/Q)^Q\ge e^u\exp(-CU_Q^2/Q)\ge e^u/2
\]
for large \(Q\). Thus above a fixed positive threshold in this
interval both denominators are at least \(e^u/4\). Extend
\begin{equation}\label{eq:diff}
 Q\left(\frac1{G_{Q,s}(u)}-\frac1{G_s(u)}\right)
 =\frac{E_Q(u)}{G_{Q,s}(u)G_s(u)}
\end{equation}
by zero outside \([-Q,U_Q]\). The preceding estimates give an
integrable majorant independent of \(Q,s\), constant on a central
interval and proportional to \(e^u\) and \(u^2e^{-u}\) on the left
and right tails, respectively. On each compact \(u\)-interval,
\eqref{eq:diff} converges uniformly in \(u,s\) to
\(u^2e^u/(2G_s(u)^2)\). Cutting off the tails by the common majorant
proves that the integral of \eqref{eq:diff} is \(J(s)+o(1)\)
uniformly. This completes the expansion.
\end{proof}

\section{Recovery of the optimal constant}\label{sec:invert}

Lemma~\ref{lem:integral} evaluates the scaled passage time in
\eqref{eq:rescale}. To recover \((\log n)/m\) for
\(n=n(\lambda_Q(s))\), Lemma~\ref{lem:discrete} tells us to subtract
\((B-1)/m\) from \eqref{eq:integral}. Thus
\begin{align}
 \frac{\log n}{m}-\log Q
 &=\Phi(s)+\frac{s-2+J(s)}{Q}+\frac{1-B}{m}+o(Q^{-1})
 \nonumber\\
 &=\Phi(s)+\frac{s-1+J(s)-B}{Q}+o(Q^{-1}).
 \label{eq:stopping}
\end{align}
Here \(1/m=1/Q+O(Q^{-2})\). The expansion holds on each fixed
compact subinterval of \(s>0\). To apply it at \(s=D\), we first
locate \(D\) in such an interval.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:profile} establishes the assertions about \(\Phi\)
and \(J\), and Lemma~\ref{lem:discrete} proves existence of \(B\).
For a nonempty compact \(K\subset\R\), choose \(0<a<b\) so that
\(\Phi(a)>\max K\) and \(\Phi(b)<\min K\).
By \eqref{eq:stopping}, for every sufficiently large \(Q\) and
every \(N\) with \(\tau\in K\),
\[
 n(\lambda_Q(a))>N>n(\lambda_Q(b)).
\]
Lemma~\ref{lem:order} implies
\(\lambda_Q(a)<1/d_N(p)<\lambda_Q(b)\).
Since \(1/d_N(p)=Q^{-p}(1+D/m)\), this proves \(a<D<b\).
We may now take \(s=D\) in \eqref{eq:stopping} on \(I=[a,b]\).
The stopping index is exactly \(N\) by Lemma~\ref{lem:order}, giving
\eqref{eq:main}.

The correction is bounded on \([a,b]\), so
\(\Phi(D)-\tau=O(Q^{-1})\). By \eqref{eq:derivative},
\(\min_{[a,b]}|\Phi'|>0\), whence
\(D-\Phi^{-1}(\tau)=O(Q^{-1})\) uniformly. Finally,
\begin{equation}\label{eq:convert}
 Q^p-d_N(p)=\frac{Q^p D}{m+D},\qquad
 \frac{Q^p}{m+D}=\frac{Q}{Q-1+D}\exp((\log Q)/m)=1+o(1)
\end{equation}
uniformly for \(D\in[a,b]\). This proves \eqref{eq:deficit}.
\end{proof}

The normalization in \eqref{eq:scale} removes a logarithmic term
that appears when the expansion is written directly for the deficit.

\begin{corollary}\label{cor:explicit}
Let \(\sigma=\Phi^{-1}(\tau)\) and put
\[
 A(\sigma)=-\frac{\sigma-1+J(\sigma)-B}{\Phi'(\sigma)} .
\]
Under the hypotheses of Theorem~\ref{thm:main}, uniformly for
\(\tau\in K\),
\begin{align*}
 D&=\sigma+\frac{A(\sigma)}{Q}+o(Q^{-1}),\\
 Q^p-d_N(p)&=\sigma+
  \frac{\sigma(\log Q+1-\sigma)+A(\sigma)}{Q}+o(Q^{-1}).
\end{align*}
\end{corollary}
\begin{proof}
Since \(D-\sigma=O(Q^{-1})\), uniform continuity of \(\Phi'\) and
\(J\) on \([a,b]\) allows us to replace
\(\Phi(D)-\Phi(\sigma)\) by \(\Phi'(\sigma)(D-\sigma)+o(Q^{-1})\)
and \(J(D)\) by \(J(\sigma)+o(1)\) in \eqref{eq:main}.
Division by \(\Phi'(\sigma)\) gives the first expansion. For the second,
use
\[
 \frac{Q^p}{m+D}
 =1+\frac{\log Q+1-D}{Q}
    +O\left(\frac{(\log Q)^2}{Q^2}\right)
\]
in \eqref{eq:convert} and substitute the first expansion.
\end{proof}

\section{Finite truncation and numerical evaluation}\label{sec:numerics}

When \(N\) is of order \((Qe^\tau)^m\), even a scalar iteration of
length \(N\) can be impractical. A comparison of \(\log n\) with
\(\log N\) suffices to decide on which side of \(D\) a trial
parameter lies. We give an explicit error bound for making this
comparison after only \(r-1\) nonterminal steps.

\begin{proposition}\label{prop:finite}
Suppose \(m\ge2\) and \(0<s\le m\). Use \eqref{eq:parameter} and set
\(c_0=3Q/(s z_*)\). If the iteration reaches an integer
\(r\ge\max(4,c_0)\), it stops in finite time and
\begin{equation}\label{eq:finite}
 L_r(s)=\log r+\int_0^{z_r}\frac{\dd t}{f(t)},\qquad
 \bigl|\log n-L_r(s)\bigr|\le\frac{c_0+12}{r-1}.
\end{equation}
\end{proposition}
\begin{proof}
In the notation of Lemma~\ref{lem:step}, integrating \(x/(1+x)\)
from \(hw^m\) to \(h\) gives
\[
 0\le h(1-w^m)-mL\le h^2/2,\qquad
 0\le e^L-1-L\le e^{1/2}h^2/(2m^2),
\]
where the second estimate uses \(0\le L\le h/m\le1/2\).
In the drift, replacing \((w-w^Q)/m\) by \((z-z^Q)/m\)
costs at most \(\lambda h\) by \eqref{eq:drift}.
For a nonterminal step put \(\delta=z-z'\).
Since \(m\lambda\le2\), the expansion of \(we^L\) gives
\[
 |\delta-h f(z)|
 \le\frac{h^2}{m}
 \left(\frac12+\frac{e^{1/2}}{2m}+m\lambda\right)
 \le\frac{3h^2}{m}.
\]
It follows from \eqref{eq:drift} that
\(|\delta/f(z)-h|\le c_0 h^2\). For \(k\ge r\) this implies
\(|\delta|\le2h f(z)\). By the Lipschitz bound in \eqref{eq:drift},
the step minimum satisfies \(F\ge(1-2h)f(z)\ge f(z)/2\).
The first inequality in \eqref{eq:reciprocal} now yields
\[
 |P_k-\ell_k|\le (8+c_0+1/2)k^{-2}.
\]
An infinite run would force \(\int_{z_{j+1}}^{z_r}\dd t/f(t)\)
to grow as \(\log((j+1)/r)+O(1)\), impossible by \eqref{eq:drift}.
For a finite run, including \(r=n\), telescoping gives
\[
 L_r(s)-\log n=\sum_{k=r}^{n-1}(P_k-\ell_k)+P_n .
\]
Using \(0\le P_n\le2/n\) and
\(\sum_{k=r}^\infty k^{-2}\le1/(r-1)\) proves \eqref{eq:finite}.
\end{proof}

Proposition~\ref{prop:finite} gives an interval for \(\log n\)
centered at \(L_r(s)\). In exact arithmetic, if its lower endpoint
exceeds \(\log N\), then \(s<D\) by Lemma~\ref{lem:order}.
If its upper endpoint is below \(\log N\), then \(s>D\).
Thus two successful comparisons bound \(d_N(p)\) through the
decreasing function \(s\mapsto Q^p m/(m+s)\).

\subsection{Evaluation of the correction}

To quantify the truncation in \eqref{eq:b}, write
\(B_j=b_j-\log j\) for \(j\ge2\). Then
\begin{equation}\label{eq:Bbound}
 |B-B_j|\le \rho_j,\qquad
 \rho_j=\frac{e(2+\log(j-1))+1}{j-1}.
\end{equation}
Indeed, for \(h=1/k\) the multiplier \(\beta_k=e^h/(1+h)\) of
\(b_k\) in \eqref{eq:b} satisfies
\(0\le\log\beta_k\le1/(2k^2)\).
All consecutive products are bounded by \(e\), so
\(b_k\le e(1+\log k)\) by iteration. Also
\(\beta_k-1\le k^{-2}\) and
\(0\le\ell_k-1/(k+1)\le k^{-2}\).
It follows that \(|b_{k+1}-b_k-\ell_k|\le(b_k+1)k^{-2}\).
Integrating the decreasing majorant
\((e(1+\log x)+1)/x^2\) from \(j-1\) to infinity gives
\eqref{eq:Bbound}.

The residual for the coefficient in \eqref{eq:stopping} is
\[
 R_Q(s)=Q\left(\frac{\log n}{m}-\log Q-\Phi(s)\right)
        -\bigl(s-1+J(s)-B\bigr).
\]
Let \(\widehat R_Q(s)\) denote the same expression with \(\log n\)
and \(B\) replaced by \(L_r(s)\) and \(B_j\), respectively.
The two truncations together satisfy
\begin{equation}\label{eq:radius}
 |R_Q(s)-\widehat R_Q(s)|\le
 \rho_j+\frac{Q}{m}\frac{c_0+12}{r-1}.
\end{equation}
Table~\ref{tab:residual} uses \(r=2^{21}\) and \(j=200001\),
for which \(B_j\simeq1.728280\). At each \(s\) the computed residual
decreases in magnitude as \(Q\) increases. The bound can increase
because \(r\) is fixed and \(c_0\) grows with \(Q\).

\begin{table}[htbp]
\centering
\caption{Estimated logarithmic stopping indices and scaled residuals.
The last column rounds the bound in \eqref{eq:radius} upwards.
It covers the two discrete truncations only.}
\label{tab:residual}
\begin{tabular}{rrrrr}
\hline
\(s\)& \(Q\)& \(L_r(s)/\log 10\)& \(\widehat R_Q(s)\)& Bound\\
\hline
0.375 & 384.500  & 1854.284  & \(-0.007068\) & 0.001698\\
0.375 & 3072.125 & 17618.904 & \(-0.001246\) & 0.011958\\
1.000 & 384.500  & 1345.489  & \(-0.008295\) & 0.000764\\
1.000 & 3072.125 & 13546.438 & \(-0.001400\) & 0.004612\\
7.500 & 384.500  & 736.122   & \(-0.056822\) & 0.000279\\
7.500 & 3072.125 & 8650.681  & \(-0.007536\) & 0.000792\\
\hline
\end{tabular}
\end{table}

For reproducibility, the prefix computation uses \(x_k=m(1-z_k)\)
with \(x_1=0\). For \(h=1/k\), compute \(v=x_k+m\lambda h\), so
\(w=1-v/m\), and update
\[
 x_{k+1}=v-(m-v)\operatorname{expm1}
   \left(\frac{\log(1+h)-\log(1+h w^m)}{m}\right),
\]
where \(\operatorname{expm1}(x)=e^x-1\).
We evaluate \(\log(1+x)\) by \(\operatorname{log1p}(x)\) and compute
\(w^m=\exp(m\operatorname{log1p}(-v/m))\). This form accumulates
small increments without subtracting successive values near \(z=1\).
For \(L_r\) we use \eqref{eq:rescale} with upper limit
\(U_Q-Qx_r/(m z_*)\), multiplying the integral by \(m\).
The substitution \(t=\log(1-u)\) on \(u<0\) shortens the integration
interval. We evaluate \(\Phi\) by integrating \(1/G_s\) on
\([-64,64]\) and subtracting \(\log(63+s)\), which replaces the
negative tail by its affine approximation. We use the same interval
for \(J\). Composite eight-point Gauss--Legendre quadrature with
panel lengths at most \(1/4\) is repeated after halving the panel
lengths. The table uses the finer values. Quadrature, integral tail
approximations and floating-point roundoff are outside the bound
in \eqref{eq:radius}.

\subsection{A prescribed matrix order}

Consider \(Q=384.5\) and \(N=10^{1345}\). With the same prefix length,
the computed values of \(L_r(s)-\log N\) are \(0.0013953\) at
\(s=1.001165\) and \(-0.0014968\) at \(s=1.001168\).
The discrete error bound in \eqref{eq:finite} is below \(0.000564\)
in both cases. Iterating \eqref{eq:y} and integrating directly in
the original \(z\) coordinate gives the same displayed values.
These comparisons give a numerical bracket of
\(1.001165\) to \(1.001168\) for \(D\), corresponding to
approximately \(389.497188\) to \(389.497191\) for \(d_N(p)\).
The bracket is subject to the numerical integration and rounding
errors just described. For comparison, inversion of the limiting
profile gives \(\sigma\simeq1.001078\), while the first expansion of
Corollary~\ref{cor:explicit} with \(B_j\) gives \(D\simeq1.001175\).
Thus the discrete and integral corrections together reduce the error
in the leading estimate of \(D\) by about an order of magnitude in
this example.

\bibliographystyle{plain}
\bibliography{refs}

@phdthesis{Ackermans1964,
  author = {Ackermans, S. T. M.},
  title = {An asymptotic method in the theory of series},
  school = {Technische Hogeschool Eindhoven},
  year = {1964},
  note = {\href{https://doi.org/10.6100/IR9599}{doi:10.6100/IR9599}}
}

@misc{Gao2007,
  author = {Gao, Peng},
  title = {Finite sections of weighted {Hardy}'s inequality},
  year = {2007},
  howpublished = {\href{https://arxiv.org/abs/0712.1777}{arXiv:0712.1777}}
}

@article{DGI2024,
  author = {Dimitrov, Dimitar K. and Gadjev, Ivan and Ismail, Mourad E. H.},
  title = {Sharp {Hardy}'s inequalities in {Hilbert} spaces},
  journal = {Journal of Spectral Theory},
  volume = {14},
  pages = {1243--1256},
  year = {2024},
  note = {\href{https://doi.org/10.4171/JST/520}{doi:10.4171/JST/520}}
}

@misc{Gadjev2026,
  author = {Gadjev, Ivan},
  title = {Two-sided estimates for the best constant in the finite
           {Hardy} inequality in {$\ell_p$}},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2612.13332v3}{arXiv:2612.13332v3}}
}

@misc{Huang2026,
  author = {Huang, Tianchi},
  title = {Finite {Hardy} phase theory for power means: An exact analytic
           shooting family through the {Carleman} parameter},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2609.10598v2}{arXiv:2609.10598v2}}
}
\end{document}